\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A sharp joint Poisson approximation for large gaps and late cars in R\'enyi parking},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\law}{\mathcal L}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\cars}{\mathcal C_L}
\newcommand{\gaps}{\mathcal G_L}

\title{A sharp joint Poisson approximation for large gaps\\
       and late cars in R\'enyi parking}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In random sequential parking of unit cars on $[0,L]$, we record the location
of each final gap of length $g$ with mark $L(g-1)$ and the location of each
car accepted at time $t$ with mark $L/t$. After dividing locations by $L$,
the joint process on $[0,1]\times[-A,B]$ has total variation distance
$\Theta_{A,B}(L^{-1})$ from a homogeneous Poisson process of intensity
$e^{-2\gamma}$ for every fixed $A,B>0$, where $\gamma$ is Euler's constant.
Consequently the scaled deficit of the largest gap and the scaled reciprocal
of the last acceptance time converge to independent exponentials of this
rate. We prove a uniform two-point bound by examining the neighbors of
each late car just before it parks. This represents both kinds of extremes
by pairs of endpoints and preserves two integrable distance variables
even when the pairs share an endpoint. Summing over the distances needed
to determine local decisions gives the sharp order of the error.
\end{abstract}

\section{Introduction}

Consider an online packing rule that accepts each proposed unit interval
whenever it fits and never moves an accepted interval. Two aspects of
the end of this procedure are particularly sensitive to gaps of length
close to one. A gap just shorter than one persists in the final packing.
A gap of length $1+s$ with $0<s<1$ admits one more car, but the set of
feasible left endpoints has length only $s$. Under unit space--time
Poisson input the waiting time for this car has mean $1/s$. Thus gaps
on opposite sides of the same threshold govern a spatial extreme of the
output and a temporal extreme of the algorithm. They are produced by
the same packing decisions, and even consecutive gaps can contribute
to these extremes.

\subsection{Model and result}

In the continuous-time version of R\'enyi's parking problem
\cite{Renyi,CFJP}, a Poisson process of intensity $dx\,dt$ on
$[0,L-1]\times(0,\infty)$ proposes cars on $[0,L]$, where $L>1$.
Process proposals in increasing time order. Accept $(x,t)$ if the
interior of $[x,x+1]$ is disjoint from all earlier accepted cars.
Equivalently, attempts occur at rate $L-1$ and their locations are
independent and uniform on $[0,L-1]$.

Write $\cars$ for the accepted proposals and $\gaps$ for the pairs
$(y,g)$ of left endpoint and length of the final uncovered gaps,
including the two end gaps. Define
\begin{equation}\label{eq:process}
 \Xi_L =
 \sum_{(y,g)\in\gaps}\delta_{(y/L,L(g-1))}
 +\sum_{(x,t)\in\cars}\delta_{(x/L,L/t)} .
\end{equation}
Almost surely all final gaps have length less than one, so the sign
of the mark distinguishes the two kinds of points. Write $M_L$ for
the largest final gap length and $T_L$ for the last acceptance time.
Set
\[
 \gamma=\lim_{n\to\infty}\left(\sum_{k=1}^n\frac1k-\log n\right),
 \qquad \lambda=e^{-2\gamma}.
\]
For a finite measure $\nu$, let $\Pi_\nu$ denote the law of a Poisson
point process with mean measure $\nu$. We equip finite point measures
with the $\sigma$-field generated by counts on Borel sets and take
$\tv(P,Q)=\sup_E|P(E)-Q(E)|$ over measurable events $E$.

\begin{theorem}\label{thm:main}
Fix $A,B>0$, let $D=[0,1]\times[-A,B]$, and put
$\nu_D(du\,dz)=\lambda\ind_D(u,z)\,du\,dz$. As $L\to\infty$,
\begin{equation}\label{eq:main}
 \tv\bigl(\law(\Xi_L|_D),\Pi_{\nu_D}\bigr)
   =\Theta_{A,B}(L^{-1}).
\end{equation}
In particular, for fixed $a,b>0$,
\begin{equation}\label{eq:tails}
 \Prob\{L(1-M_L)>a,\ L/T_L>b\}
    =e^{-\lambda(a+b)}+O_{a,b}(L^{-1}).
\end{equation}
The pair $(L(1-M_L),L/T_L)$ converges in distribution to two
independent $\Exp(\lambda)$ variables, with $\lambda$ denoting the rate.
\end{theorem}

The estimate applies simultaneously to all events determined by the
locations and marks in $D$. For example, it controls the joint counts
in any finite collection of disjoint Borel subsets of $D$ with the
same error bound, independently of the number of sets. The limiting
intensity is the same on the two sides of zero. We derive this identity
from a single vacancy probability in Section~\ref{sec:means}.

\subsection{Related work}

Coffman, Flatto, Jelenkovi\'c, and Poonen \cite[Theorem~1]{CFJP}
proved that for each fixed $L>2$ the tail $\Prob(T_L>t)$ has order
$t^{-1}$ as $t\to\infty$, with constants depending on $L$.
Theorem~\ref{thm:main} treats times proportional to the growing
interval length. In particular, for $c>0$ it gives
$\Prob(T_L\le cL)\to e^{-\lambda/c}$.
Coffman, Flatto, and Jelenkovi\'c \cite{CFJ} studied the distribution
of vacant intervals. The classical formulas for the gap density and
the approach to saturation are reviewed by Talbot, Tarjus, Van Tassel,
and Viot \cite[eqs.~(6)--(10)]{Talbot}.

Dong and Mani \cite[Theorem~1.3]{DongMani} obtained threshold bounds
for the largest gap. In their normalization with rods of length two,
gaps within $o(1/L)$ of two are absent with high probability, whereas
gaps within $L^{-1+\varepsilon}$ of two occur with high probability
for each $\varepsilon>0$. They also proved a positive-probability
bound at scale $1/L$. Kumar \cite[Theorem~7.7, p.~84]{Kumar} states
an exponential limit for the largest gap normalized by the number of
cars. The proof there takes a two-point estimate for nearby large gaps
as a hypothesis. Corollary~\ref{cor:count} in Section~\ref{sec:count}
bounds the sum over nearby gap pairs directly and gives the
count-normalized law with
rate $\lambda/\eta$, where $\eta$ is the limiting car density.

\subsection{Proof strategy}

We use spatial stabilization, a standard approach to random sequential
packing \cite{PY}, together with the point process version of Stein's
method \cite{BB}. Two estimates connect these methods in the present
problem.

In Section~\ref{sec:local} we associate each selected gap with its
final neighbors and each selected car with its neighbors just before
acceptance. Write $d$ for the distance between the two neighbors.
The main contributions come from $d$ near two. Below two, the allowed range has width $A/L$.
Above two, the absence of attempts in a feasible interval of length $d-2$ up to time
$L/B$ gives an integrable exponential bound. We show that two distinct
objects cost two such factors even if their defining intervals overlap.
This yields a probability of order at most $L^{-2}$ for simultaneous
occurrence in two specified half-unit cells.

An isolated early car prevents decisions on one side from
affecting the other. We index each cell contribution by the distance
searched to find such cars on both sides. The events used for the
two-point bound depend on input in fixed neighborhoods of the cells.
Consequently we can retain geometric decay in the search distance
while imposing the two-point bound (Lemma~\ref{lem:search}).
Summing these estimates in Section~\ref{sec:poisson} avoids the
logarithmic factor in the neighborhood size that would result from
a common search cutoff of order $\log L$.

\section{Construction and spatial localization}\label{sec:construction}

Couple the finite model to a Poisson input $\mathcal P$ of intensity
$dx\,dt$ on $\R\times(0,\infty)$ by restricting the left endpoints to
$[0,L-1]$. Almost surely there are no time ties, no proposals at any
specified position, and no pairs of proposals at any specified distance,
in particular at distances $0,1,2$. These assertions follow by conditioning
on the point count in each of a countable exhaustion by bounded boxes.
We use them also for distances to either of two fixed walls.

\begin{lemma}\label{lem:barriers}
The input $\mathcal P$ defines a stationary, reflection-invariant
parking process on the line. In a length-three interval of proposal
positions, suppose that up to time one the only proposal is in the
middle unit. This proposal is accepted in every bounded domain
containing the interval and using the same input there. Two disjoint
intervals satisfying this condition determine, together with the input
between them, all decisions between the two forced cars for all times.
\end{lemma}

\begin{proof}
Every possible conflict with the unique early proposal has its position
in the test interval and arrives later. Thus the proposal is accepted
and all its conflicts are rejected. For two such proposals at positions
$b_-<b_+$, fix their acceptance and remove their conflicts. The remaining
positions between them lie in $[b_-+1,b_+-1]$ and cannot conflict with
any position outside $[b_-,b_+]$. Induction in time order up to each
integer horizon proves agreement of all interior decisions. This also
determines the final gaps between the two cars.

The test succeeds with probability $e^{-3}$, independently on disjoint
grid intervals of length three. Almost surely there are successes
arbitrarily far in both directions. On each compact interval the
decisions therefore stabilize for all times as the bounded input
domains increase to the line. This gives a measurable construction
independent of the exhaustion. Comparison with translated and reflected
exhaustions yields stationarity and reflection invariance in the
coordinate of the left endpoints.
\end{proof}

At every positive time the accepted positions are almost surely
unbounded in both directions. Indeed, repeat the test with horizon
$s$ for each positive rational $s$, obtaining success probability
$s e^{-3s}$. The positions are locally finite by unit separation.

For the finite model introduce two artificial positions $-1,L$ at time
zero, called walls. The first attempted car fits, and at most
$\lfloor L\rfloor$ cars fit, so $0<T_L<\infty$ almost surely.
In either model consecutive final positions $p<q$ define a gap
\[
 y=p+1,\qquad g=q-p-1.
\]
If $g>1$, every proposal in $(p+1,q-1)$ would have fit at its arrival,
since the accepted set only increases. Almost surely every open interval
with rational endpoints inside the input domain receives proposals,
contradicting adjacency. The distance null events exclude $g=1$,
including at the walls.

\subsection{Cells and selected objects}

For the rest of the proof fix $A,B>0$, assume $L\ge\max\{10,B,4A\}$,
and put $H=L/B$. Constants denoted by $C$ may change from line to
line and depend only on $A,B$. Select gaps with $1-A/L\le g<1$ and
cars with $t\ge H$. Let $w$ denote the physical starting position $y$
of a gap or $x$ of a car. Write $X$ for the point measure of selected
objects on the line with $w\in[0,L)$, scaled as in \eqref{eq:process},
and $X^{\mathrm{fin}}=\Xi_L|_D$. Partition $[0,L)$ into cells
\[
 I_i=[a_i,a_i+1/2)\cap[0,L),\qquad a_i=i/2,\qquad
 0\le i<\lceil 2L\rceil .
\]
All selected finite objects have their starts in these cells. Denote
by $X_i,X_i^{\mathrm{fin}}$ the contributions with $w\in I_i$ and put
$N_i=X_i(D)$, $N_i^{\mathrm{fin}}=X_i^{\mathrm{fin}}(D)$. In each model the physical
intervals of the selected objects have disjoint interiors and lengths
at least $3/4$. Thus every cell contributes at most one atom.

\subsection{Poisson integration}

We recall the integration rule used below. Let $P$ denote either input,
with space--time domain $S$. For any nonnegative measurable $\varphi$,
\begin{equation}\label{eq:mecke}
 \E\sum_{(v_1,\ldots,v_k)\in P^k_{\ne}}
 \varphi\left(v_1,\ldots,v_k,P-\sum_{j=1}^k\delta_{v_j}\right)
 =\int_{S^k}\E\varphi(v_1,\ldots,v_k,P)\,dv_1\cdots dv_k ,
\end{equation}
where the sum is over ordered distinct proposals. To verify the formula,
restrict the tuple to a box of volume $V$ and condition on the outside
input and the inside count $n$. The inside points are independent
uniform points. Multiplication of the Poisson weight by
$n!/(n-k)!$ for the choices and by $V^{-k}$ for the tuple density
gives $e^{-V}V^{n-k}/(n-k)!$ for $n\ge k$. Summing over $n$ and
exhausting the domain proves \eqref{eq:mecke}.

\section{The common intensity}\label{sec:means}

For $\ell\ge2$ let $E(\ell,t)$ be the probability that a fixed open
interval of length $\ell$ contains no accepted \emph{left endpoints}
by time $t$ on the line. Define
\[
 f(t)=\exp\left(-2\int_0^t\frac{1-e^{-v}}{v}\,dv\right),
 \qquad F(t)=t^2 f(t).
\]

\begin{lemma}\label{lem:vacancy}
For $\ell\ge2$ and $t>0$,
\begin{equation}\label{eq:vacancy}
 E(\ell,t)=e^{-(\ell-2)t}f(t),\qquad
 F(t)=\lambda\exp\left(-2\int_t^\infty\frac{e^{-v}}{v}\,dv\right).
\end{equation}
The mean measure of accepted proposals on the line is $dx\, f(t)\,dt$.
\end{lemma}

\begin{proof}
Count the first acceptance in $(0,\ell)$ by time $t$. An inserted
proposal at $(x,v)$ with $0<x<\ell$ is this first acceptance precisely
when there is no earlier accepted position in
$(0,\ell)\cup(x-1,x+1)$. Insertion preserves earlier decisions by
time ordering in bounded domains and Lemma~\ref{lem:barriers} applied
away from $x$. At deterministic $v$ there is almost surely no
simultaneous proposal. The union has length $\ell+1-x$ for $0<x<1$,
length $\ell$ for $1\le x\le\ell-1$, and length $x+1$ for
$\ell-1<x<\ell$. By \eqref{eq:mecke} and stationarity,
\begin{equation}\label{eq:volterra}
 1-E(\ell,t)=\int_0^t\left((\ell-2)E(\ell,v)
               +2\int_0^1 E(\ell+u,v)\,du\right)dv .
\end{equation}
Each bounded measurable solution is absolutely continuous in $t$
for fixed $\ell$. An integrating factor gives
\[
 E(\ell,t)=e^{-(\ell-2)t}
 -2\int_0^t e^{-(\ell-2)(t-v)}
       \int_0^1 E(\ell+u,v)\,du\,dv .
\]
If two solutions differ by at most $M$ uniformly on
$[2,\infty)\times[0,T]$, iteration bounds their absolute difference
there by $M(2t)^n/n!$ for every $n\ge0$. Indeed, the exponential
kernel is at most one and the induction step uses
$2\int_0^t M(2v)^n/n!\,dv=M(2t)^{n+1}/(n+1)!$. Letting $n\to\infty$ proves uniqueness.
The asserted formula for $E$ has the correct initial value and
solves \eqref{eq:volterra} because
$f'(t)/f(t)=-2\int_0^1 e^{-ut}\,du$.
An inserted car fits exactly when $(x-1,x+1)$ is vacant, an event
of probability $E(2,t)=f(t)$. This proves the mean measure assertion
by \eqref{eq:mecke}.

To identify the constant in $F$, integrate a geometric sum to get
\[
 \sum_{k=1}^n\frac1k=\int_0^n\frac{1-(1-v/n)^n}{v}\,dv .
\]
Subtract $\log n=\int_1^n dv/v$. The integrand on $(0,1)$ is bounded
by one, and on $[1,n]$ the remaining integrand is bounded in absolute
value by $e^{-v}/v$. Extending by zero beyond $n$ and taking dominated
limits gives
\[
 \gamma=\int_0^1\frac{1-e^{-v}}v\,dv-\int_1^\infty\frac{e^{-v}}v\,dv .
\]
Substitution into $2\log t+\log f(t)$ yields the formula for $F$.
\end{proof}

\begin{lemma}\label{lem:gaps}
The mean measure of final gaps on the line for $3/4\le g<1$ is
$dy\,h(g)\,dg$, where
\begin{equation}\label{eq:h}
 h(g)=2\int_0^\infty t e^{-gt} f(t)\,dt .
\end{equation}
This density extends to a continuously differentiable function on
$[3/4,1]$ with $h(1)=\lambda$.
\end{lemma}

\begin{proof}
A gap of length less than one is permanent from the arrival of its
later bounding car. Insert a proposal at $(p,t)$ and let $q$ be the
first earlier accepted position to the right of $p-1$. Such a position
exists almost surely. For $g>0$ the condition $q>p+1+g$ means exactly
that the proposal fits and creates a right gap longer than $g$, up
to null events. Indeed, it excludes every conflict and makes $q$ the
right neighbor. Conversely, acceptance excludes earlier positions in
$(p-1,p+1)$, so the right neighbor must be $q$.
The probability is $E(2+g,t)=e^{-gt}f(t)$. Its negative derivative
in $g$ gives the density $t e^{-gt}f(t)$ including the probability
of acceptance.

For a right gap $y=p+1$. Reflection of the endpoint process about $p$
gives the same length density for a left gap, whose earlier bounding
position is $p-1-g$ and whose start is $y=p-g$. Both changes
$(p,g)\mapsto(y,g)$ have absolute Jacobian one. Adding the two
contributions in \eqref{eq:mecke} counts each final gap in the stated
range exactly once, including both gaps if created together. Integration
over $t$ gives \eqref{eq:h}.

Since $f\le1$, differentiation under the integral gives
\[
 |h'(g)|\le K:=2\int_0^\infty t^2 e^{-3t/4}\,dt<\infty
 \qquad (3/4\le g\le1).
\]
Finally $F'(t)=2t e^{-t} f(t)$ and $F(0)=0$. Hence
\[
 h(1)=\int_0^\infty F'(t)\,dt=\lim_{t\to\infty}F(t)=\lambda
\]
by Lemma~\ref{lem:vacancy}.
\end{proof}

Write $\mu_L=\E X$. Under $y=Lu$, $g=1+z/L$ the absolute Jacobian
is one, and under $x=Lu$, $t=L/z$ it is $L^2/z^2=t^2$. Therefore
$\mu_L$ has density with respect to $du\,dz$ given almost everywhere
on $D$ by
\[
 m_L(u,z)=
 \begin{cases}
  h(1+z/L),&-A\le z<0,\\
  F(L/z),&0<z\le B .
 \end{cases}
\]
There is no mass at zero. From \eqref{eq:vacancy},
$0\le\lambda-F(t)\le 2\lambda e^{-t}/t$. Lemma~\ref{lem:gaps}
then gives
\begin{equation}\label{eq:meanerror}
 \int_D |m_L-\lambda|\,du\,dz
 \le \frac{KA^2}{2L}+\frac{2\lambda B e^{-H}}{H}\le \frac{C}{L}.
\end{equation}
Couple the Poisson processes by taking a common process of density
$\min(m_L,\lambda)$ and independent residual processes. The integral
in \eqref{eq:meanerror} bounds the probability of any residual point,
so $\tv(\Pi_{\mu_L},\Pi_{\nu_D})\le C/L$.

\section{Local bounds for one and two selected objects}\label{sec:local}

The event that a cell contributes an atom may depend on distant input.
We first construct necessary events supported on fixed intervals. The
support restriction will allow us to combine rarity with spatial
localization in Section~\ref{sec:search}. Throughout this section,
input in a spatial set means all proposals with left endpoints in the
set, intersected with the input domain in the finite model.

\begin{lemma}\label{lem:local}
Let $C_i=[a_i-4,a_i+4]$. There are events $U_i,U_i^{\mathrm{fin}}$ determined
by the respective inputs in $C_i$ such that
\begin{equation}\label{eq:one}
 \{N_i=1\}\subset U_i,\qquad
 \{N_i^{\mathrm{fin}}=1\}\subset U_i^{\mathrm{fin}},\qquad
 \Prob(U_i)+\Prob(U_i^{\mathrm{fin}})\le C/L .
\end{equation}
For $i\ne j$ there are events $V_{ij},V_{ij}^{\mathrm{fin}}$
determined by the respective inputs in $C_i\cup C_j$ such that
\begin{equation}\label{eq:inclusions}
 \{N_i=N_j=1\}\subset V_{ij},\qquad
 \{N_i^{\mathrm{fin}}=N_j^{\mathrm{fin}}=1\}\subset V_{ij}^{\mathrm{fin}},
\end{equation}
and
\begin{equation}\label{eq:two}
 \Prob(V_{ij})+\Prob(V_{ij}^{\mathrm{fin}})\le C/L^2 .
\end{equation}
All inclusions hold almost surely.
\end{lemma}

\begin{proof}
We give one construction for both models, allowing the two walls
in the finite model only.

\smallskip
\noindent\textbf{The defining pair.}
For a selected gap take the two consecutive final positions $p<q$
bounding the gap. For a selected car $(x,t)$ take the consecutive
positions $p<q$ straddling $x$ immediately before time $t$. Write
$d=q-p$. In the car case $x\in[p+1,q-1]$ and
\begin{equation}\label{eq:latevoid}
 (p+1,q-1)\times(0,H)
 \quad\text{contains no proposal}.
\end{equation}
Every position in this interval is feasible at $t-$ and hence at all
earlier times. A proposal there before $H\le t$ would have been accepted
and would still separate $p$ and $q$.

If $d>5/2$, the interval $[p+1,q-1]$ extends at least $1/4$ on one
side of $x$. For $x\in I_i$ this forces an event $W_i$ defined as
follows. Some grid interval of length $1/16$ with endpoints in
$a_i+(1/16)\Z$, contained in $C_i$ and in the domain of proposal
positions, receives no attempt before $H$. Such a grid interval fits
strictly inside the feasible interval on the indicated side of $x$.
There are at most $128$ choices, so in either model
\begin{equation}\label{eq:wide}
 \Prob(W_i)\le128e^{-H/16}.
\end{equation}

For all remaining objects with $w\in I_i$, both defining positions
belong to $C_i$. For a gap they are $w-1,w+g$, and for a car both
are within $3/2$ of $x$. The corresponding ranges of $d$ are
\[
 J_-=[2-A/L,2),\qquad J_+=[2,5/2],
\]
respectively. At most one position can be a wall. Regard a wall as
having time zero, and let $m$ be the later time of the pair.

\smallskip
\noindent\textbf{Vacancy at creation.}
The two positions were adjacent as soon as the later one arrived,
by permanence. Suppose first that $q$ arrived last. Every position
present at $m-$ was at most $p$ or at least $q+1$, by adjacency and
the fit of $q$. Thus every point of $(p+1,q)$ was feasible then.
If $p$ arrived last, every earlier position was at most $p-1$ or at
least $q$, so $(p,q-1)$ was feasible. Set
\[
 K=
 \begin{cases}
 (p+1,q),& q\text{ arrived last},\\
 (p,q-1),& p\text{ arrived last}.
 \end{cases}
\]
For a left wall this gives $(0,q)$ and for a right wall $(p,L-1)$.
In each case $K$ is inside the proposal domain and $K\times(0,m)$
is empty of proposals. Indeed, any such proposal would have fit and
would have remained in $K$ at $m-$.

Call two proposal positions $p<q$ in $C_i$, allowing one to be a wall,
a \emph{candidate} if $d\in J_-\cup J_+$, the rectangle
$K\times(0,m)$ is empty of proposals, and \eqref{eq:latevoid} holds
when $d\in J_+$. The times of the pair define $m$ and $K$ without
any test of acceptance. Both rectangles have spatial projections in
$C_i$. Take $U_i$ in each model to be the union of $W_i$ and the
event that there is a candidate in $C_i$. This proves the inclusions
in \eqref{eq:one}.

\smallskip
\noindent\textbf{Integrating the void probabilities.}
Consider one candidate or two distinct candidates. Denote the pairs
by $e$, their distances by $d_e$, and the sum of the times of the
distinct real proposals by $S$. Write $V$ for the area of the union
of all required empty rectangles. Even if the rectangles overlap,
\begin{equation}\label{eq:area}
 V\ge c_0\left(S+H\sum_e(d_e-2)_+\right),
 \qquad c_0=1/10,\qquad u_+=\max(u,0).
\end{equation}
Indeed, for each pair $V\ge(d_e-1)m_e\ge 3m_e/4$ and
$V\ge H(d_e-2)_+$. There are at most four times and two excess
terms, so the parenthesis is bounded by $(16/3+2)V$.

Apply \eqref{eq:mecke} to the distinct real proposals. Testing the
voids only against the remaining Poisson process gives the upper bound
$e^{-V}$, since an inserted proposal might itself violate a required
void. By \eqref{eq:area} each time integral costs at most $1/c_0$
and a free distance variable costs at most
\begin{equation}\label{eq:distance}
 \int_{J_-\cup J_+} e^{-c_0 H(d-2)_+}\,dd
 \le \frac{A}{L}+\frac{1}{c_0 H}.
\end{equation}
For one pair use coordinates $(p,d)$ with $p$ ranging over an
interval of length eight, or just $d$ when a wall is fixed. The
absolute Jacobian is one. Thus the expected number of candidates is
at most $C/L$. Together with \eqref{eq:wide} this proves
\eqref{eq:one}.

\smallskip
\noindent\textbf{Shared endpoints.}
Two distinct selected objects outside the wide-gap exception give
distinct pairs. The ranges $J_-$ and $J_+$ are disjoint, a final
gap is unique for its pair, and a car inserted between two positions
permanently separates them. For $V_{ij}$ in each model take the union
of $W_i$, $W_j$, and the event that there are distinct candidates,
one in $C_i$ and one in $C_j$. This gives \eqref{eq:inclusions}.

There are finitely many ways to identify the four endpoint labels
and assign walls. For each pattern, draw an edge between the two
vertices of each pair. The graph consists of two disjoint edges or
a path of length two. Each component contains at most one wall, since
its spatial diameter is at most five and the walls are $L+1$ apart.
Root each component at its wall if present and otherwise at a fixed
vertex of the component. Use the positions of the real roots and the
two edge lengths as coordinates. Each child's position equals its
parent's position plus or minus the edge length, with the sign fixed
by the endpoint labels. In increasing order of depth the transformation
is triangular with absolute Jacobian one.

Thus two distance integrals remain even for pairs with a common
endpoint. Each real root is confined to a specified interval of
length eight. Dropping the other spatial constraints and applying
\eqref{eq:area}--\eqref{eq:distance} bounds the expected number of
candidate pairs per pattern by
\[
 8^2 c_0^{-4}\left(\frac{A}{L}+\frac{1}{c_0H}\right)^2 .
\]
Summing over the patterns and adding the two bounds from
\eqref{eq:wide} proves \eqref{eq:two}.
\end{proof}

\section{Search distances and the finite boundary}\label{sec:search}

For cell $i$, at step $r\ge1$ test the two length-three intervals
on the line given by
\[
 4+3(r-1)<|x-a_i|\le4+3r .
\]
Use the success criterion of Lemma~\ref{lem:barriers}. Let $R_i$
be the first step at which both tests succeed. For fixed $i$ the
steps are independent, with success probability $e^{-6}=1-\theta$.
In particular $\Prob(R_i>r)=\theta^r$ for integers $r\ge0$. Define
\[
 Q_{ir}=[a_i-4-3r,a_i+4+3r],
 \qquad Y_{ir}=\ind_{\{R_i=r\}}X_i .
\]
The event $\{R_i=r\}$ can be tested using only input in $Q_{ir}$.
On this event the two forced cars enclose $C_i$, so all decisions
and final gaps needed for $X_i$ are determined between them. Thus
$Y_{ir}$, including its mark when present, is measurable with respect
to the input in $Q_{ir}$.

\begin{lemma}\label{lem:search}
For $r,s\ge1$ and distinct cells $i,j$,
\begin{align}
 p_{ir}:=\Prob(N_i=1,R_i=r)
     &\le \frac{C}{L}\theta^{r-1},\label{eq:searchone}\\
 \Prob(N_i=N_j=1,R_i=r,R_j=s)
     &\le \frac{C}{L^2}\theta^{\max(r,s)-1}.\label{eq:searchtwo}
\end{align}
Moreover, in the coupling of Section~\ref{sec:construction},
\begin{equation}\label{eq:boundary}
 \tv\bigl(\law(X^{\mathrm{fin}}),\law(X)\bigr)
 \le\Prob(X^{\mathrm{fin}}\ne X)\le C/L .
\end{equation}
\end{lemma}

\begin{proof}
The first $r-1$ steps at $i$ are independent of $U_i$, giving
\eqref{eq:searchone} by Lemma~\ref{lem:local}. For the pair take the
search of length $m=\max(r,s)$, choosing $i$ in a tie. Of its first
$m-1$ steps, discard any step that meets $C_i\cup C_j$. The tests
avoid their own central interval, and the other interval has length
eight, meeting at most five length-three test intervals on either
side. Thus at most ten steps are discarded. All retained steps must
fail, and their outcomes are mutually independent and independent of
$V_{ij}$. Consequently the probability in \eqref{eq:searchtwo} is at most
$\Prob(V_{ij})\theta^{m-1-10}$, proving \eqref{eq:searchtwo}.

For the comparison to the finite input set
\[
 k_i=\max\left\{0,\left\lfloor
        \frac{\min(a_i,L-1-a_i)-4}{3}\right\rfloor\right\}.
\]
If $R_i\le k_i$, both successful intervals lie wholly in the common
input, and Lemma~\ref{lem:barriers} gives $X_i^{\mathrm{fin}}=X_i$ with all
marks preserved. A discrepancy therefore requires both $R_i>k_i$
and $U_i\cup U_i^{\mathrm{fin}}$. These events are independent, as the
tests use only input outside $C_i$. Hence
\[
 \Prob(X^{\mathrm{fin}}\ne X)\le \sum_i\Prob(X_i^{\mathrm{fin}}\ne X_i)
      \le \frac{C}{L}\sum_i\theta^{k_i}\le \frac{C}{L}.
\]
Indeed, $k_i=0$ confines the cell to a bounded distance from an end,
and each positive value confines $a_i$ to two intervals of length
three. Every value thus occurs a bounded number of times on the
half-unit mesh.
\end{proof}

\section{Poisson approximation and extremes}\label{sec:poisson}

We give the local dependence bound for point measures in the form
needed here. The proof uses the immigration and death process of the
Stein method for Poisson processes \cite{BB}. Keeping the entire atom
in each summand allows arbitrary dependence between its location and
its mark.

\begin{lemma}\label{lem:stein}
Let $(Y_\alpha)_{\alpha\in\mathcal I}$ be a finite family of random
measures on $D$, each zero or a unit atom. Suppose
$\alpha\in B_\alpha\subset\mathcal I$ and $Y_\alpha$ is independent
of the entire family $(Y_\beta)_{\beta\notin B_\alpha}$.
Put $I_\alpha=Y_\alpha(D)$, $p_\alpha=\E I_\alpha$,
$Y=\sum_\alpha Y_\alpha$ and $\mu=\E Y$. Then
\begin{equation}\label{eq:stein}
 \tv(\law(Y),\Pi_\mu)
 \le\sum_\alpha\sum_{\beta\in B_\alpha}p_\alpha p_\beta
   +\sum_\alpha\sum_{\beta\in B_\alpha\setminus\{\alpha\}}
        \E(I_\alpha I_\beta).
\end{equation}
\end{lemma}

\begin{proof}
For an event indicator $h$ and a finite point measure $\xi$, let
$P_t h(\xi)$ be the expectation of $h$ after independently retaining
each point with probability $e^{-t}$ and adding an independent
Poisson process with mean measure $(1-e^{-t})\mu$. Poisson thinning
and superposition imply $P_sP_t=P_{s+t}$ and invariance of $\Pi_\mu$.
Write $\Pi_\mu h$ for the expectation under that law and set
\[
 G(\xi)=-\int_0^\infty(P_t h(\xi)-\Pi_\mu h)\,dt,\qquad
 \Delta_x G(\xi)=G(\xi+\delta_x)-G(\xi).
\]
Couple the process started at $\xi$ to one started with law $\Pi_\mu$
using common additions. The probability of any surviving initial
point in the two processes is at most $(\xi(D)+\mu(D))e^{-t}$.
This bounds the absolute integrand and gives at most linear growth
of $G$. Coupling with one or two extra initial points gives
\begin{equation}\label{eq:diff}
 |\Delta_xG(\xi)|\le\int_0^\infty e^{-t}\,dt=1,\qquad
 |\Delta_y\Delta_xG(\xi)|\le\int_0^\infty 2e^{-2t}\,dt=1 .
\end{equation}
Only simultaneous survival contributes to the second difference.

The semigroup identity and the integrable bound give
\[
 P_sG(\xi)-G(\xi)=\int_0^s(P_t h(\xi)-\Pi_\mu h)\,dt .
\]
Divide by $s$ and let $s\downarrow0$. On the right the limit is
$h(\xi)-\Pi_\mu h$, since the probability of any change tends to zero.
Each initial point is removed with probability $s+O(s^2)$ and the
additions have mean measure $(s+O(s^2))\mu$. The expected number
of changes on the event of at least two changes is $O_{\xi,\mu}(s^2)$
by the second factorial moment of the sum of the independent binomial
and Poisson counts. The first bound in \eqref{eq:diff} therefore yields
\begin{equation}\label{eq:generator}
 h(\xi)-\Pi_\mu h
 =\int_D\Delta_xG(\xi)\,\mu(dx)
  -\int_D\Delta_xG(\xi-\delta_x)\,\xi(dx).
\end{equation}

Take expectations in \eqref{eq:generator} at $\xi=Y$ and split the integrals according to
$\mu_\alpha=\E Y_\alpha$ and $Y_\alpha$, respectively. For each
$\alpha$ put $Y^{(\alpha)}=\sum_{\beta\notin B_\alpha}Y_\beta$.
Replacing $Y$ and $Y-\delta_x$ in the two differences by
$Y^{(\alpha)}$ gives terms that cancel by independence. For the first
integral, telescoping the second bound in \eqref{eq:diff} bounds
the expected replacement error by
$p_\alpha\sum_{\beta\in B_\alpha}p_\beta$. In the second integral
$Y_\alpha=\delta_x$ whenever it contributes, so the removal of the
other neighbors costs at most
$\sum_{\beta\in B_\alpha\setminus\{\alpha\}}\E(I_\alpha I_\beta)$
in expectation. Summing and taking the supremum over $h$ proves
\eqref{eq:stein}.
\end{proof}

\begin{proposition}\label{prop:line}
For the scaled process on the line,
$\tv(\law(X),\Pi_{\mu_L})\le C/L$.
\end{proposition}

\begin{proof}
First keep only the summands $Y_{ir}$ with $r\le n$, writing $X^{(n)}$
for their sum. For $\alpha=(i,r)$ use as neighbors all $(j,s)$
with $Q_{js}\cap Q_{ir}\ne\varnothing$. The union of the input
regions of all nonneighbors is disjoint from $Q_{ir}$, which gives
the joint independence required in Lemma~\ref{lem:stein}.
For fixed $i,r,s$ at most $C(1+r+s)$ indices $j$ qualify, because
$|a_i-a_j|\le8+3r+3s$. Distinct indices with the same cell cannot
both contribute. Thus \eqref{eq:searchone} and \eqref{eq:searchtwo}
give
\begin{align*}
 \tv\bigl(\law(X^{(n)}),\Pi_{\E X^{(n)}}\bigr)
 &\le \frac{C\lceil2L\rceil}{L^2}
   \sum_{r,s\ge1}(1+r+s)
     \left(\theta^{r+s-2}+\theta^{\max(r,s)-1}\right)\\
 &\le \frac{C}{L}.
\end{align*}
The series converges because exactly $2m-1$ pairs have maximum $m$.
By \eqref{eq:searchone} the omitted atoms have expected count
$\sum_i\sum_{r>n}p_{ir}\to0$ as $n\to\infty$. This bounds the
probability of changing $X$ and also the distance between the two
Poisson laws, by adding an independent process of the omitted mean.
Passing to the limit proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The triangle inequality gives
\begin{align*}
 \tv\bigl(\law(X^{\mathrm{fin}}),\Pi_{\nu_D}\bigr)
 &\le \tv\bigl(\law(X^{\mathrm{fin}}),\law(X)\bigr)
       +\tv\bigl(\law(X),\Pi_{\mu_L}\bigr)
       +\tv(\Pi_{\mu_L},\Pi_{\nu_D})\\
 &\le C/L
\end{align*}
by \eqref{eq:boundary}, Proposition~\ref{prop:line}, and
\eqref{eq:meanerror}. For the lower bound, a car in the finite
model starts at $x\le L-1$. Hence $X^{\mathrm{fin}}$ has no point in
$(1-1/L,1]\times(0,B]$, where the target count is Poisson
with mean $\lambda B/L$. Testing for a hit gives
\[
 \tv\bigl(\law(X^{\mathrm{fin}}),\Pi_{\nu_D}\bigr)
 \ge 1-e^{-\lambda B/L}\sim\frac{\lambda B}{L}.
\]
This proves \eqref{eq:main}.

Set $S_L=L(1-M_L)$ and $Z_L=L/T_L$. Almost surely both variables
are positive. The largest negative mark is $-S_L$ and the smallest
positive mark is $Z_L$. Including the two outer edges of the mark
interval gives, for $a,b>0$,
\[
 \Prob(S_L>a,Z_L>b)
 =\Prob\{\Xi_L([0,1]\times[-a,b])=0\}
 =e^{-\lambda(a+b)}+O_{a,b}(L^{-1}).
\]
This proves \eqref{eq:tails}. Testing vacancy on the negative and
positive halves of this same rectangle gives the respective marginal tails $e^{-\lambda a}$
and $e^{-\lambda b}$ up to the same order of error.
Inclusion--exclusion now yields
\[
 \Prob(S_L\le a,Z_L\le b)
 =(1-e^{-\lambda a})(1-e^{-\lambda b})+O_{a,b}(L^{-1}).
\]
If either argument is nonpositive the distribution function vanishes.
The limiting distribution function is continuous everywhere, which
proves joint weak convergence.
\end{proof}

\subsection{Sharpness away from the boundary}

The exclusion of two selected starts from a single cell also detects
the error in the interior. In fact, fix intervals $J\subset(0,1)$ and
$K\subset[-A,B]$ of positive lengths. Restrict both processes further
to $J\times K$. The upper bound persists since restriction is a
measurable map. There are $m=2L|J|+O(1)$ full cells with
$I_i/L\subset J$. Under the Poisson law the counts in
$(I_i/L)\times K$ are independent with common mean
$\rho=\lambda|K|/(2L)$. The probability that at least one such count
exceeds one is
\[
 1-\bigl(e^{-\rho}(1+\rho)\bigr)^m
 \sim \frac{m\rho^2}{2}
 \sim \frac{\lambda^2 |J|\,|K|^2}{4L}.
\]
This event is impossible for the parking process. Thus the same
order holds on every such subrectangle, including those containing
only one type of mark.

\section{Nearby gaps and normalization by the car count}\label{sec:count}

Write $n_L=|\cars|$ and list the lengths of the final gaps from left
to right as $g_0,\ldots,g_{n_L}$. Put
\[
 \eta=\int_0^\infty f(t)\,dt .
\]
This number is finite and positive by Lemma~\ref{lem:vacancy}.
The next bound controls the total contribution of nearby pairs in
the spatial ordering of the gaps.

\begin{corollary}\label{cor:count}
For fixed $v>0$ and all integers $r\ge1$, for sufficiently large $L$,
\begin{equation}\label{eq:ranks}
 \E\sum_{\substack{0\le k,l\le n_L\\1\le |k-l|\le r}}
 \ind_{\{g_k\ge 1-v/n_L,\ g_l\ge 1-v/n_L\}}
 \le C_v\,r/L .
\end{equation}
Moreover,
\[
 \frac{n_L}{L}\xrightarrow{\Prob}\eta,\qquad
 n_L(1-M_L)\ \Longrightarrow\ \Exp(\lambda/\eta).
\]
The same exponential limit holds if the maximum is taken only over
the interior gaps.
\end{corollary}

\begin{proof}
Since $L=n_L+\sum_{k=0}^{n_L}g_k<2n_L+1$, for $L\ge3$ we have
$n_L\ge L/3$. Every gap counted at threshold $1-v/n_L$ is therefore
selected with $A=3v$ and $B=1$. Consecutive gap starts differ by
one plus the preceding gap length, which is less than two in total.
Hence starts at rank distance at most $r$ differ by less than $2r$.
Distinct selected gaps occupy distinct cells and each ordered cell
pair accounts for at most one ordered gap pair. Summing
Lemma~\ref{lem:local} over the $O(Lr)$ possible ordered cell pairs
proves \eqref{eq:ranks}.

For the car density let $J_{ir}$ count all cars on the line starting
in $I_i$ if $R_i=r$, and let $J_{ir}=0$ otherwise. Each $J_{ir}$
is an indicator determined by input in $Q_{ir}$. Their sum $J_L$
has mean $L\eta$ by Lemma~\ref{lem:vacancy}. On $R_i\le k_i$ the
two models agree on every car in the cell. Since each model has at
most one car there,
\[
 \E|J_L-n_L|\le\sum_i\theta^{k_i}=O(1).
\]
For disjoint $Q_{ir},Q_{js}$ the covariance vanishes. Otherwise
\[
 |\Cov(J_{ir},J_{js})|
 \le\min\{\E J_{ir},\E J_{js}\}
 \le\theta^{\max(r,s)-1}.
\]
Counting intersecting intervals as in Proposition~\ref{prop:line}
shows that
\[
 \Var(J_L)\le C\lceil2L\rceil
       \sum_{r,s\ge1}(1+r+s)\theta^{\max(r,s)-1}=O(L).
\]
One may first sum over bounded search lengths and then pass to the
limit in square mean, since for fixed $L$ every partial sum is bounded
by the number of cells. Chebyshev's and Markov's inequalities give
$n_L/L\to\eta$ in probability. Multiplying $L(1-M_L)$ by $n_L/L$
and applying Theorem~\ref{thm:main} and Slutsky's theorem yields the
claimed exponential law.

Finally, the left end gap starts at zero and the right end gap starts
in $[L-1,L)$. At threshold $1-v/n_L$ the probability that either gap
reaches the threshold is $O_v(L^{-1})$ by \eqref{eq:one} on the
bounded number of cells meeting these sets. Removing both end gaps
therefore preserves the limit.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

@article{Renyi,
  author  = {R{\'e}nyi, Alfr{\'e}d},
  title   = {On a one-dimensional problem concerning random space filling},
  journal = {Publ. Math. Inst. Hungar. Acad. Sci.},
  volume  = {3},
  pages   = {109--127},
  year    = {1958}
}

@article{CFJP,
  author  = {Coffman, Jr., E. G. and Flatto, L. and Jelenkovi{\'c}, P. and Poonen, B.},
  title   = {Packing random intervals on-line},
  journal = {Algorithmica},
  volume  = {22},
  number  = {4},
  pages   = {448--476},
  year    = {1998},
  doi     = {10.1007/PL00009233},
  note    = {\url{https://doi.org/10.1007/PL00009233}}
}

@article{CFJ,
  author  = {Coffman, Jr., E. G. and Flatto, L. and Jelenkovi{\'c}, P.},
  title   = {Interval packing: The vacant interval distribution},
  journal = {The Annals of Applied Probability},
  volume  = {10},
  number  = {1},
  pages   = {240--257},
  year    = {2000},
  doi     = {10.1214/aoap/1019737671},
  note    = {\url{https://doi.org/10.1214/aoap/1019737671}}
}

@article{Talbot,
  author  = {Talbot, J. and Tarjus, G. and Van Tassel, P. R. and Viot, P.},
  title   = {From car parking to protein adsorption: An overview of sequential adsorption processes},
  journal = {Colloids and Surfaces A: Physicochemical and Engineering Aspects},
  volume  = {165},
  number  = {1-3},
  pages   = {287--324},
  year    = {2000},
  doi     = {10.1016/S0927-7757(99)00409-4},
  note    = {\url{https://doi.org/10.1016/S0927-7757(99)00409-4}}
}

@article{DongMani,
  author  = {Dong, Dingding and Mani, Nitya},
  title   = {Maximum gaps in one-dimensional hard-core models},
  journal = {Electronic Communications in Probability},
  volume  = {28},
  pages   = {1--12},
  year    = {2023},
  doi     = {10.1214/23-ECP552},
  note    = {\url{https://doi.org/10.1214/23-ECP552}}
}

@misc{Kumar,
  author = {Kumar, Ganesh P.},
  title  = {Exact finite-length theory of uniform car parking: Spatial laws, absorption, and aggregation},
  year   = {2026},
  eprint = {2608.22671},
  archivePrefix = {arXiv},
  note   = {\href{https://arxiv.org/abs/2608.22671v1}{arXiv:2608.22671v1}}
}

@article{PY,
  author  = {Penrose, Mathew D. and Yukich, J. E.},
  title   = {Limit theory for random sequential packing and deposition},
  journal = {The Annals of Applied Probability},
  volume  = {12},
  number  = {1},
  pages   = {272--301},
  year    = {2002},
  doi     = {10.1214/aoap/1015961164},
  note    = {\url{https://doi.org/10.1214/aoap/1015961164}}
}

@article{BB,
  author  = {Barbour, A. D. and Brown, T. C.},
  title   = {Stein's method and point process approximation},
  journal = {Stochastic Processes and their Applications},
  volume  = {43},
  number  = {1},
  pages   = {9--31},
  year    = {1992},
  doi     = {10.1016/0304-4149(92)90073-Y},
  note    = {\url{https://doi.org/10.1016/0304-4149(92)90073-Y}}
}
\end{document}